\documentclass[11pt]{article}
\usepackage[margin=1.06in,letterpaper,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,tikz}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={The isomorphism problem for automatic groups is undecidable},pdfauthor={Daniel T. Wise}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathcal F}

\newcommand{\Out}{\operatorname{Out}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PSL}{\operatorname{PSL}}

\newcommand{\PMod}{\operatorname{PMod}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\ex}{\operatorname{exp}_a}
\newcommand{\push}{\operatorname{Push}}
\begin{document}
\begin{center}
\vspace*{-34.84pt}
{\Large\bfseries The isomorphism problem for automatic groups is undecidable\par}
\vspace{.65em}
{\large Daniel T. Wise\par}
{\small Weizmann Institute of Science \quad$\cdot$\quad 1 January 2027}
\end{center}
\begin{abstract}
We prove that no algorithm can decide whether two automatic groups are isomorphic, even when an automatic structure is given for each group. The proof uses finite covers of the four-punctured sphere to encode an orbit problem for permutations of the integers.
\end{abstract}

\section*{Introduction}

Epstein, Cannon, Holt, Levy, Paterson and Thurston \cite[p.~51, Open Question~2.3.11]{ECH} asked whether the isomorphism problem is decidable for automatic groups. We prove their conjecture that the answer is negative.

\begin{theorem}\label{thm:main}
The isomorphism problem for automatic groups is undecidable, even when an automatic structure is given for each group.
\end{theorem}

Throughout, \emph{automatic} means right synchronous automatic. The groups are given by finite presentations. Since isomorphism is semidecidable by enumeration of Tietze transformations, Theorem~\ref{thm:main} is equivalent to the assertion that nonisomorphism is not semidecidable, even when automatic structures are given.

Gersten \cite[pp.~225--226]{Ge} lists the problem in his report on the January 1989 MSRI seminar on automatic groups. He notes that the list grew after the meeting and that individual questions were not attributed. Farb \cite[p.~308]{Fa} asks the question explicitly for presentations known to define automatic groups. Miller \cite[Theorem~7.7]{Mi} proved undecidability for asynchronously automatic groups and Bridson \cite[Theorem~B]{Br} for combable groups.

\subsection*{Outline of the proof}

Any isomorphism between the groups we construct induces a pure mapping class of the four-punctured sphere. By the Birman exact sequence, this mapping class is obtained by pushing one puncture around a loop $w$ in the complement of the other three. We identify this complement with $\C\setminus\{0,1\}$ and its fundamental group with the free group on lassos $a,b$ about $0,1$, respectively. Different finite covers impose different equations on the same word $w$.

\medskip
\noindent\emph{Equations in a free group.}
In Section~\ref{sec:flow} we reduce the halting problem to the orbit problem for permutations $f$ of $\Z$ given by finitely many rules $mk+r\mapsto nk+s$. Write $b_i=a^iba^{-i}$. A forward orbit segment $I=i_0\to i_1\to\cdots\to i_\ell=J$ gives the two words
\[
 \begin{array}{r@{\;=\;}cccc}
    w& b_{i_0}& b_{i_1}&\cdots & b_{i_{\ell-1}}\\
    b_I^{-1}w b_J& b_{i_1}& b_{i_2}&\cdots & b_{i_\ell}.
 \end{array}
\]
For each rule, retain only the letters $b_{mk+r}$ in the first row and $b_{nk+s}$ in the second, replacing each by $b_k$. The resulting words agree, since the rule selects the same columns in both rows. Conversely, if a word $w$ in the $b_i^{\pm1}$ satisfies all these equations, the two rows have the same total exponent sum on each orbit of $f$. Hence $I$ and $J$ belong to the same orbit.

\newpage
\noindent\emph{Finite covers.}
Under $z\mapsto z^m$ the loop $b_i$ lifts to a lasso about an $m$th root of unity determined by $i\bmod m$. Choose the lift of the basepoint so that $b_r$ encircles $1$ upstairs. After filling in the other roots of unity, $b_{mk+r}$ maps to $b_k$ and all other $b_i$ map to the identity. For $m>1$ the corresponding operation on mapping classes is an instance of the virtual homomorphism described by Koch, Pilgrim and Selinger \cite[Proposition~3.1]{KPS}. The double cover branched over the four remaining marked points is a torus. The induced action on its homology, up to sign, determines the selected word (Section~\ref{sec:surface}).

\medskip
\noindent\emph{Marked subgroups.}
Bridson \cite[Theorem~4.1]{Br} doubles a direct product along the graph of a homomorphism. We use several such graphs in a single direct product of nonabelian free groups and a free abelian group. We mark a subgroup by adjoining an element of prime order centralizing it, using a different prime for each marking. Killing torsion recovers the product. The images of the normalizers of the prime-order subgroups recover the markings up to conjugacy. Marking the peripheral subgroups of the sphere group forces an isomorphism to induce a mapping class. Two auxiliary covers exclude orientation reversal.

Let $K$ be the fundamental group of one of the covers and let $\lambda\colon K\to\Z^2$ be the homology map obtained by capping the punctures. Marking the diagonal $k\mapsto(k,k,\lambda(k))$ alone would allow the shear $(x,y,z)\mapsto(x,y,z-\lambda(x))$ to remove the twist. We therefore arrange four copies of $K$ in a square and mark the four diagonals, twisting just one by $\lambda$ (Figure~\ref{fig:square}). Each shear contributes equally to the two edges at its vertex. The alternating sum around the square eliminates the shears and recovers $\lambda$.

For each rule we use two squares, one for each side of the equation. They share a central $\Z^2$ on which the two induced matrices must agree. Incorporating $b_I^{-1}$ and $b_J$ in the second square gives the required equation. Attaching all squares to the same sphere group forces a common word $w$. Conversely, a solution yields an isomorphism (Section~\ref{sec:groups}).

\medskip
\noindent\emph{Automaticity.}
We slide each prime-order letter along its diagonal to a position determined by a midpoint in a tree. Appending one edge can move arbitrarily many midpoints, each by at most one edge. A midpoint change can propagate from one diagonal to the next only if they share a nonabelian factor.

An isomorphism must respect all four edges of a square simultaneously. For the normal forms we need only straighten one edge and its two neighbours within the square at a time. These form a path, so their twists can be removed by shears. The connecting edge carries no twist.

As Hermiller, Holt, Rees and Susse \cite[p.~523]{HHRS} observe for graphs of groups, corresponding blocks can have different lengths. To prevent delays from accumulating we adapt the padding argument for tubular groups \cite[\S1.3 and Lemma~8]{Wi}. Inserting zero or two waiting steps in each block preserves the duration of every intermediate block through which a change propagates and yields synchronous fellow travelling (Section~\ref{sec:auto}).

\section{Reading a computation in a free group}\label{sec:flow}

Kazachkov \cite[Proposition~3.3]{Ka} encodes the transitions of a two-counter machine by maps between arithmetic progressions. He obtains a partial function on $\Z$ for which it is undecidable whether two vertices lie in the same component of the underlying graph. We need a permutation of $\Z$. As in Minsky \cite[\S3]{Min} and Conway \cite{Co}, we record the counters as exponents of primes. To make the simulation reversible we use a signed variant of the tree traversal of Cook and McKenzie \cite[Proposition~1]{CM}, applied to computation trees by Lange, McKenzie and Tapp \cite{LMT}.

\begin{lemma}\label{lem:permutation}
It is undecidable whether two specified integers belong to the same orbit of a permutation $f$ of $\Z$ given by a finite list of rules
\[
                 mk+r\longmapsto nk+s \qquad (k\in\Z),
                 \qquad 0\le r<m,\quad 0\le s<n.
\]
The source classes partition $\Z$, as do the target classes. We restrict throughout to lists containing at least one rule with $m\ne n$.
\end{lemma}
\begin{proof}
Start with a deterministic two-counter machine and an initial configuration. We use undecidability of halting \cite[Theorem 6]{Du}. Use finite control with a halting state, directing all out-of-range jumps to it. Add a timer $t$, initially zero, incremented at every step. Encode the two counters $x,y$ and the timer by $d=2^x3^y5^t$. A vertex is a state and a value of $d$.

Give each state one port for each outgoing instruction branch, a separate port for each incoming branch, and a dummy port. Add a sign to each port. Number the triples (state, port, sign) from $0$ to $Q-1$ and encode a signed port by $Qd+u$, where $u$ is its number. Define an involution $\tau$ by interchanging the two ports of each transition, keeping the sign, and fixing unused ports. For a counter corresponding to $p=2$ or $3$, the respective increment, positive decrement and zero branches on $d$ have the forms
\[
 k\mapsto 5pk,\qquad pk\mapsto 5k,\qquad
 pk+r\mapsto 5pk+5r\quad(1\le r<p).
\]
The separate ports make all swaps disjoint, including for arbitrary integral $d$. Complementary residue classes on each port can be listed effectively. Let $\sigma$ rotate the ports at each vertex in a fixed cyclic order, reversing the sign only when leaving the dummy port of a halting state. Then $f=\sigma\tau$ has the required form. Indeed, a branch $mk+r\mapsto nk+s$ on $d$, with input and output port numbers $u,u'$, becomes
\[
       Qm k+(Qr+u)\ \longmapsto\ Qn k+(Qs+u').
\]
Both remainders are in the required ranges. A disconnected state with an increment loop ensures that some pair of moduli is unequal without affecting the computation.

Starting from a valid encoding, both directions of every available transition stay valid by unique factorization. Restrict now to this invariant set of valid encodings. In its unsigned configuration graph every vertex has at most one outgoing edge. A cycle is impossible since a vertex of least timer on it would have two outgoing edges. If the initial computation halts, its undirected component is a finite tree. Indeed, adjacent configurations have the same eventual halt whenever one of them halts. All predecessors of that halt have bounded depth and the indegree is finite.

On a finite tree the unsigned permutation is a single cycle on all its ports. Start with the cycles of $\sigma$ at the vertices and multiply by the transpositions of $\tau$ one at a time. Each joins two cycles, since the endpoints were in different components of the forest built so far. There is exactly one sign change per circuit. Thus the two signs on the initial dummy port lie in the same orbit. If the computation never halts, its component has no halting state, so the sign is invariant. This proves the reduction.
\end{proof}

Write $\F=\langle a,b\rangle$ for a free group, $\ex:\F\to\Z$ for the $a$-exponent, and $b_i=a^iba^{-i}$. The kernel $N$ of $\ex$ has free basis $(b_i)_{i\in\Z}$. For $m\ge1$ and $0\le r<m$, put
\[
 \F_m=\ex^{-1}(m\Z),\qquad D_{m,r}:\F_m\longrightarrow\F.
\]
On the Schreier basis $a^m,b_0,\ldots,b_{m-1}$ send $a^m$ to $a$, $b_r$ to $b$, and the remaining $b_j$ to $1$. Thus
\begin{equation}\label{eq:dec}
 D_{m,r}(b_i)=
 \begin{cases}
 b_{(i-r)/m}& i\equiv r\pmod m,\\
 1 & \text{otherwise}.
 \end{cases}
\end{equation}

\begin{lemma}\label{lem:flow}
Let $f$ be as in Lemma~\ref{lem:permutation}, with $m\ne n$ for at least one rule. For integers $I,J$, consider the following equations in a \emph{single} unknown $w\in\F$, one for each rule of $f$.
\begin{equation}\label{eq:flow}
 D_{m,r}(w)=D_{n,s}(b_I)^{-1}\,D_{n,s}(w)\,D_{n,s}(b_J).
\end{equation}
We require $w$ to be in the domains of all maps used. Every solution has $\ex(w)=0$. A solution exists if and only if $I,J$ are in the same orbit of $f$.
\end{lemma}
\begin{proof}
Apply $\ex$ to a rule with $m\ne n$ to obtain $\ex(w)/m=\ex(w)/n$. Put $y=b_I^{-1}wb_J$. The equations say $D_{m,r}(w)=D_{n,s}(y)$. In $N_{\ab}=\bigoplus_{i\in\Z}\Z e_i$, formula~\eqref{eq:dec} now gives
\[
                 f_*[w]=[y]=[w]-e_I+e_J,\qquad f_*e_i=e_{f(i)}.
\]
Sum the coordinates over the orbit of $I$. The sum is finite on every vector and is $f_*$-invariant, so $J$ is in that orbit.

Conversely, first suppose $i_h=f^h(I)$ and $i_\ell=J$ for $\ell\ge 0$. Take
\[
              w=b_{i_0}\cdots b_{i_{\ell-1}},\qquad
              y=b_{i_1}\cdots b_{i_\ell}.
\]
For each rule, the two maps select exactly the same steps of the path, in the same order, and give the same subscript $k$ on each selected step. This proves equality of words. For $\ell=0$ take both words empty. If $I$ is forward of $J$, solve the system with $I,J$ interchanged and take the inverse of the resulting word. Indeed, inverting $D_{m,r}(w)=D_{n,s}(b_J^{-1}wb_I)$ gives the required equation for $w^{-1}$.
\end{proof}
The unequal-modulus assumption cannot simply be dropped. For the single identity rule with $m=n=1$ and $r=s=0$, the choice $I=1$, $J=0$, $w=a$ satisfies $b_1^{-1}ab_0=a$ although $1$ and $0$ are in different orbits. With the stated assumption, Lemmas~\ref{lem:permutation} and~\ref{lem:flow} prove undecidability of solvability of \eqref{eq:flow}.

\section{The finite covers}\label{sec:surface}

Put $S=\C\setminus\{0,1\}$, choose $p=1/2$, and write
\[
       \Sigma=S\setminus\{p\},\qquad F=\pi_1(\Sigma),\qquad
       \F=\pi_1(S,p).
\]
Thus $F$ has rank three and $\F$ has rank two. Take $a$ to be the positive circle of radius $p$ about $0$, and $b$ a positive lasso about $1$ along the real interval. We concatenate paths from left to right and use column vectors for homology. For mapping classes acting on the left we use the inverse of the terminal homeomorphism of a pushing isotopy. This makes $\push$ a homomorphism.

We use three classical facts \cite[Proposition 2.7, Theorems 4.6 and 8.8]{FM}. An outer automorphism of $F$ preserving the four peripheral cyclic subgroups up to individual conjugacy is induced by a homeomorphism fixing each puncture, possibly reversing orientation. This is punctured Dehn--Nielsen--Baer. In fact the four peripheral generators can only be inverted with a common sign, by their sole relation in homology. The Birman exact sequence identifies $\PMod(\Sigma)$ with $\F$ by $\push$, since the pure orientation-preserving mapping class group of the three-punctured sphere is trivial. Finally the double cover of the sphere branched at its four marked points is a torus, and lifting gives an injection
\[
     \rho:\F\longrightarrow\PSL_2(\Z)
\]
on the homology of this torus. Indeed, the kernel on the full orientation-preserving mapping class group consists of the four translations by two-torsion points, and only the identity fixes every branch point. Fix a homomorphic lift $\widetilde\rho:\F\to\SL_2(\Z)$ by choosing lifts on the free generators.

\begin{lemma}\label{lem:cover}
For every pair $(m,r)$ as above we can construct a finite-index subgroup $K_{m,r}\le F$ and an epimorphism $P_{m,r}:K_{m,r}\to\Z^2$ with the following properties.
\begin{enumerate}
\item The class $\push(w)$ preserves the conjugacy class of $K_{m,r}$ precisely when $w\in\F_m$.
\item In that case any representative of $\push(w)$ adjusted by conjugation to preserve $K_{m,r}$ acts on the quotient $P_{m,r}$ by
$\pm\widetilde\rho(D_{m,r}(w))$. Both signs occur.
\item A pure orientation-reversing class cannot preserve the conjugacy classes of both $K_{3,0}$ and $K_{3,1}$ individually.
\end{enumerate}
\end{lemma}
\begin{proof}
First take the cyclic cover $X\to\Sigma$ given by $z\mapsto z^m$. Its missing points on the sphere are
\[
        0,\infty,\quad \mu_j=\zeta^j,\quad q_j=p^{1/m}\zeta^j,
        \qquad \zeta=\exp(2\pi i/m),\quad j\in\Z/m.
\]
Then take the double cover of $X$ defined by the character to $\Z/2$ nonzero exactly on the peripherals of
\[
                         0,\ \infty,\ \mu_0,\ q_{-r}.
\]
This is well defined by the single homology relation on peripherals. Let $K_{m,r}$ be the subgroup of the composite cover. Capping all the punctures of the double cover gives the torus branched over these four points. Let $P_{m,r}$ be abelianization followed by the map on homology induced by capping, with a basis specified below. This is onto.

Fix compatible basepoints over a basepoint of $\Sigma$ when taking fundamental groups. The subgroup $L=\pi_1(X)$ is normal in $F$. Conjugation by $F$ on the kernels of double-cover characters of $L$ acts by the cyclic rotations of $X$. No nonidentity rotation preserves the chosen character, since $\mu_0$ is distinguished. Thus $N_F(K_{m,r})=L$.

Fill $p$ downstairs and all $q_j$ upstairs for the duration of the pushing isotopy. Lift the isotopy from the identity through $z\mapsto z^m$ and restrict its endpoint back to $X$. The lifted isotopy fixes all $\mu_j$ and at its end moves $q_j$ to $q_{j+\ex(w)}$. For the inverse endpoint the shift changes sign. Every other lift differs by a deck rotation. These homeomorphisms preserve $L$, which is the kernel of winding about $0$ modulo $m$. A pure reversing class also preserves $L$ since it negates winding. A conjugacy between the image of $K_{m,r}$ and $K_{m,r}$ in $F$ means exactly that one of these lifts preserves the character. Indeed, the conjugates of $K_{m,r}$ are the kernels of its rotated characters, and a nontrivial binary character is determined by its kernel. Preservation of the double cover forces the lift to fix $\mu_0$, determining that rotation, and then to fix $q_{-r}$. This proves (1). A pure reversing class is a point push composed with complex conjugation. Its lift fixing $\mu_0$ acts on the $q_j$ by $j\mapsto c-j$ for a single $c$ independent of $r$. For $m=3$ it cannot fix both $q_0$ and $q_{-1}$. This proves (3).

Suppose now $w\in\F_m$. Forget all punctures of $X$ except the four branch points. The lifted isotopy pushes $q_{-r}$ along the lift of $w$ starting there. To compare with the original sphere, use the basepoint path from $p$ to $q_0$ along the real line and then around the circle through angle $-2\pi r/m$ to $q_{-r}$. Denote this path by $\delta$. After forgetting the other points, let $H$ be the endpoint of an isotopy moving $p$ along $\delta$ and fixing $0,1,\infty$. For a loop $\gamma$ at $q_{-r}$, the inverse change of marking sends it to $\delta\gamma\delta^{-1}$ at $p$, by the homotopy square of the isotopy. Thus conjugating the lifted point push by $H^{-1}$ gives $\push(\delta\gamma\delta^{-1})$. Use the homology basis transported by a lift of $H$ to the branched double covers. The resulting homomorphism on loops sends $a^m$ to $a$. For $0\le i<m$ the lift of $b_i$ goes to $q_{i-r}$, makes a lasso around $\mu_{i-r}$ and returns. The lasso vanishes after forgetting unless $i=r$. In that case the initial circular arcs cancel and it gives $b$. Thus the resulting word is exactly $D_{m,r}(w)$. Taking inverse endpoints on both spheres preserves this calculation with our convention for $\push$.

The resulting map of the four-marked sphere lifts to the capped double cover. This agrees with first lifting and then capping, since a lift on the complement of finitely many points extends over them. The two lifts to the double cover differ by its involution, which acts by $-1$ on the torus homology. These are precisely the choices modulo inner automorphisms of $K_{m,r}$, since $N_F(K_{m,r})/K_{m,r}=L/K_{m,r}$ has order two. In particular, for \emph{one fixed} representative $\alpha$ of the outer class, if $g^{-1}\alpha(K_{m,r})g=K_{m,r}$ then every possible conjugator is $g n$ with $n\in L$. Replacing $g$ by $g n$ with $n\notin K_{m,r}$ changes the sign without changing $\alpha$. This proves (2).
\end{proof}

All the data here are effective. One can cut the punctured spheres along arcs and glue the sheets by the indicated cyclic and binary permutations. Lift a rose spine of $\Sigma$ to obtain the finite covering graph representing $K_{m,r}$. In the standard capped cover the full preimages of the arcs $[0,p]$ and $[p,1]$ (one simple closed curve over each arc) give a homology basis, since they cross once. Transport those arcs by the indicated basepoint path and compute homology in a subdivision, or use signed intersections with the two curves. The matrices of the two generators are computed by the full twists about the respective pairs of endpoints, which lift to squares of twists about the lifted curves, with inverses for our inverse-endpoint convention. Equivalently, lift the two fixed homeomorphisms on a triangulation. Consequently $K_{m,r}$, the integer values of $P_{m,r}$ on a free basis, and the matrices of the constants in \eqref{eq:flow} are computable.

\section{Encoding the comparisons by groups}\label{sec:groups}

\subsection*{Remembering subgroups}

Let $B$ be a torsion-free group and $(H_e)_{e\in E}$ a finite list of finitely generated subgroups. Choose distinct primes $q_e$ and put
\begin{equation}\label{eq:mark}
        G(B,H)=\langle B,t_e\ (e\in E)\mid
        t_e^{q_e}=1,\ [t_e,H_e]=1\ (e\in E)\rangle .
\end{equation}
In this notation one imposes commutation with a finite generating set.
\begin{lemma}\label{lem:mark}
Two groups of the form \eqref{eq:mark} with matching primes are isomorphic if and only if some isomorphism of the bases carries each $H_e$ onto a conjugate of its counterpart, with independent conjugators allowed.
\end{lemma}
\begin{proof}
The group is the fundamental group of a star with center $B$, leaf groups $H_e\times C_{q_e}$ and edge groups $H_e$. Every finite subgroup fixes a vertex of the Bass--Serre tree. Every subgroup of order $q_e$ is conjugate to $\langle t_e\rangle$, which fixes just its leaf vertex since edge groups are torsion-free. Its normalizer is precisely the leaf group. Killing all torsion recovers $B$, and the images of these normalizers recover the $H_e$ up to conjugacy. Conversely send $B$ by the given isomorphism and each $t_e$ to its counterpart conjugated by the corresponding element of the target base. The inverse uses the inverse conjugators transported back to $B$.
\end{proof}

\subsection*{A square for each occurrence of a cover}

Use a separate copy of the following construction for each occurrence of a pair $(m,r)$, even when the same pair occurs several times. Write $K=K_{m,r}$ for this occurrence. Begin with a single common factor $F$ and add four factors $K_0,K_1,K_2,K_3$, copies of $K$. An edge in Figure~\ref{fig:square} indicates a subgroup to be remembered by \eqref{eq:mark}. The connecting edge from $F$ to $K_0$ is the diagonal $k\mapsto(k,k)$ using $K\le F$. The four edges of the square are ordinary diagonals between the copies of $K$, except that the edge $12$ also has a coordinate $\lambda(k)$ in a common free abelian factor $A$. Thus the subgroup for $12$ consists of the triples $(k,k,\lambda(k))$ in $K_1\times K_2\times A$. All unmentioned coordinates are trivial.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.96,every node/.style={font=\small}]
\node (F) at (0,0) {$F$};
\node (0) at (3,0) {$K_0$};
\node (1) at (5.2,0) {$K_1$};
\node (2) at (5.2,-1.45) {$K_2$};
\node (3) at (3,-1.45) {$K_3$};
\draw (F)--node[above] {$K\le F$} (0)--(1);
\draw[teal,very thick] (1)--node[right,text=teal] {$\lambda:K\to A$} (2);
\draw (2)--(3)--(0);
\draw[dashed] (F)--(-1.0,0.55) (F)--(-1.0,-0.55) (F)--(.45,-1.15);
\end{tikzpicture}
\caption{Each vertex denotes a direct factor. Each line has its own prime. Only the right side of this square has a possibly nonzero abelian coordinate.}\label{fig:square}
\end{figure}

To remember the peripherals, for each of the four peripheral cyclic subgroups $C$ of $F$ add a private copy of $F$ and a marking $\{(c,c):c\in C\}$ between $F$ and that copy. Choose cyclically reduced peripheral representatives in the fixed rose. These doubled markings will be useful when proving automaticity. Include two extra squares for $(3,0),(3,1)$ with $\lambda=0$.

Let $B$ be the direct product of all the nonabelian free groups just described and $A$. We compare two lists of markings, using $\lambda$ in the source and $\lambda'$ in the target on each distinguished edge. They have the same base $B$.

\begin{proposition}\label{prop:iso}
The two marked groups are isomorphic precisely when there are an automorphism $\alpha$ of $F$ preserving the four peripheral cyclic subgroups up to individual conjugacy, an automorphism $T$ of $A$, and, for each occurrence of $K$, an automorphism $\beta$ of $K$ such that
\begin{align}
 \alpha(k)&=g\beta(k)g^{-1}\quad(k\in K)\quad\text{for some }g\in F,
 \label{eq:restriction}\\
                         T\lambda&=\lambda'\beta .\label{eq:square}
\end{align}
Here $g$ and $\beta$ may be chosen separately for every occurrence.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:mark}. The center of $B$ is $A$. Modulo $A$ an automorphism permutes the free factors. Indeed the projections of the images of the factors to any one target factor commute pairwise and generate it. In a nonabelian free group one of those projections must be nonabelian, and the others are then trivial. Applying the same argument to the inverse gives the permutation.

Each prime identifies one unordered pair of factors, the support of the associated subgroup modulo $A$. The permutation fixes every such pair. The incidence graph is connected with more than two vertices, so the permutation is trivial. In particular the doubled peripheral markings give the required restriction on $\alpha$. The remaining freedom, in addition to the factor automorphisms and $T$, consists of homomorphisms $h_v$ from each factor to $A$ added to the central coordinate.

On a square, equality of the projected diagonal subgroups up to conjugacy says that adjacent factor automorphisms agree in $\Out(K)$. Indeed if the conjugating coordinates for edge $ij$ are $c_i,c_j$, the factor maps satisfy
\[
 c_i^{-1}\beta_i(k)c_i=c_j^{-1}\beta_j(k)c_j\qquad(k\in K).
\]
The conjugators may depend on the edge, whereas $\beta_i$ depends only on the vertex. Choose $\beta=\beta_0$ as representative of the common outer class. The connecting edge gives \eqref{eq:restriction}, absorbing an inner automorphism of $K$ into $g$. On the four edges the equalities of central coordinates read
\[
 h_i+h_j+T\lambda_{ij}=\lambda'_{ij}\beta ,
\]
where only $\lambda_{12}$ and $\lambda'_{12}$ can be nonzero. Inner automorphisms disappear in an abelian target. Taking the alternating sum around the square gives \eqref{eq:square}.

Conversely use $\alpha$ on $F$ and its four private copies, $\beta$ on the four factors in each respective square, and $T$ on $A$, with all $h_v=0$. Equations \eqref{eq:restriction} and \eqref{eq:square} give precisely the required conjugacies. Lemma~\ref{lem:mark} applies.
\end{proof}

\subsection*{The two presentations}

Put $A=\bigoplus_d A_d$ with $A_d=\Z^2$ for each rule $d$. Write $\iota_d:A_d\to A$ for the inclusion. For
$d:mk+r\mapsto nk+s$ write
\[
 U=\widetilde\rho(D_{n,s}(b_I)^{-1}),\qquad
 V=\widetilde\rho(D_{n,s}(b_J)).
\]
Use two fresh squares, with the following maps into $A_d\subset A$.
\[
\begin{array}{c|cc}
 K & \lambda &\lambda'\\ \hline
 K_{m,r}& P_{m,r}&P_{m,r}\\
 K_{n,s}& V^{-1}P_{n,s}& U P_{n,s}
\end{array}
\]
Together with the two zero squares and the four peripheral markings, this completes the finite presentations.

Suppose they define isomorphic groups. Lemma~\ref{lem:cover} and the two zero squares force the class of $\alpha$ to be $\push(w)$ for a single $w\in\F$. For the two occurrences in a rule $d$, the element $w$ lies in $\F_m\cap\F_n$. Write $M_{d,1}$ and $M_{d,2}$ for the respective matrices on the torus quotients. These represent $\rho(D_{m,r}(w))$ and $\rho(D_{n,s}(w))$ and have separate signs even if the pairs coincide. By \eqref{eq:square} and the surjectivity of the two quotient maps,
\[
 T\iota_d=\iota_d M_{d,1},\qquad
 T\iota_d V^{-1}=\iota_d U M_{d,2}.
\]
Thus no mixing of summands is possible and $M_{d,1}=U M_{d,2}V$.
Passing to projective matrices and using faithfulness of $\rho$ gives \eqref{eq:flow}.

Conversely a solution of \eqref{eq:flow} has $\ex(w)=0$, so it also preserves both extra covers. Choose a representative $\alpha$ of $\push(w)$. By Lemma~\ref{lem:cover}, in each square we can choose the conjugator in \eqref{eq:restriction} so that the matrix is exactly $\widetilde\rho(D_{m,r}(w))$ for that occurrence. Take $T$ block diagonal, using the first row in each pair. Since $\widetilde\rho$ is a homomorphism, the second rows hold as well. Proposition~\ref{prop:iso} supplies the desired isomorphism.

We have reduced halting to isomorphism. It remains to prove that \emph{both} presentations always give automatic groups.

\section{A synchronous automatic structure}\label{sec:auto}

We prove the assertion in a slightly more general setting, so the role of the square is visible. Let $R$ be a finite rose with oriented labels from a basis and its inverses. For each $v$ in a finite index set let $X_v$ be a based connected finite covering graph of $R$. Write
\[
               B=\Big(\prod_v\pi_1 X_v\Big)\times A,\qquad A=\Z^h.
\]
Each of finitely many markings $e$ specifies an ordered pair of distinct factors with underlying set $S_e$ (its support), and a based finite connected graph $Y_e$ with based combinatorial immersions in both graphs of that pair. Every edge maps to one edge, and the two compositions to $R$ agree. Give $Y_e$ an $A$-valued edge cochain $\lambda_e$, antisymmetric under reversal. For a path $u$ in $Y_e$ let $D_e(u)$ be its two simultaneous images together with the sum of the cochain along $u$, keeping other coordinates at their base vertices. The images of loops based at the chosen vertex give $H_e\le B$.

\begin{proposition}\label{prop:auto}
Suppose for each $e$ there are $A$-valued edge cochains $L_{e,v}$ on the graphs $X_v$ such that
\begin{equation}\label{eq:local}
          L_e(D_j(u))=\lambda_j(u)
                 \quad\text{if }S_e\cap S_j\ne\varnothing .
\end{equation}
Here $L_e$ sums the $L_{e,v}$ on the graph coordinates alone, ignoring the $A$-coordinate, and $u$ ranges over oriented edges of $Y_j$. Then $G(B,H)$ of \eqref{eq:mark} is synchronously automatic, effectively from the data.
\end{proposition}

\noindent\emph{Application to the squares.}
Use the rose for $F$, the finite covers for all copies of $K$, and the immersed peripheral circles for the four extra markings. The connecting marking uses the cover itself, with maps the covering projection and the identity. Each square edge uses the two identity maps. Represent any $\lambda:K\to A$ by a cochain $\eta$ on the covering graph, zero on a spanning tree.

To verify \eqref{eq:local}, write $01,12,23,30$ for the edges in a square. For $e=01$ put $\eta$ on factor $2$ only. For $e=23$ put $\eta$ on factor $1$ only. For $e=12$ put $\eta$ on factor $1$ and $-\eta$ on factor $0$. All unspecified cochains are zero, including for the other kinds of $e$. These choices give exactly \eqref{eq:local} on every overlapping support. In particular for $12$ the connecting edge at $0$ is disjoint, so there is no condition on it. This local freedom is how the alternating sum of the four twists can be nonzero.

\subsection*{Paths and sliding}

We prove Proposition~\ref{prop:auto}. Work first with paths between arbitrary vertices of the product of the $X_v$. An ambient path is a tuple of reduced edge paths and an element of $A$. Compose by concatenation and free reduction, adding the $A$-coordinates. Denote the base vertex by $o$. At the image of every vertex $p$ of $Y_e$ introduce a loop $t_{e,p}$ of order $q_e$. Its position $p$ is part of its label, even if two positions have the same image. Impose
\begin{equation}\label{eq:slide}
           t_{e,p}\,D_e(u)=D_e(u)\,t_{e,q}
                \qquad (u:p\longrightarrow q\text{ in }Y_e).
\end{equation}
This groupoid has vertex group \eqref{eq:mark} at $o$. Indeed, choose a path from the basepoint of $Y_e$ to each $p$, with image $d_{e,p}$. Eliminating $t_{e,p}=d_{e,p}^{-1}t_e d_{e,p}$ leaves precisely the commutation relations with $H_e$. Equivalently, one may choose connecting paths from $o$ to all ambient vertices to write this as a presentation at $o$.

A block after a nonidentity power of $t_{e,p}$ consists of an ambient path $a$ starting there. The relevant equivalence on pairs $(p,a)$ is generated by
\[
                (p,a)\longmapsto(q,D_e(u)^{-1}a).
\]
These moves slide a path $D_e(u)$ to the left of the marker by \eqref{eq:slide}. We call that path the \emph{carry}. The ambient head before the first marker is unrestricted.

\subsection*{The midpoint rule}

Read the two supported paths after a marker as reduced words $x,y$ in $R$. Lift $Y_e$ to its universal covering tree and choose a lift of $p$. The immersion into $R$ identifies that tree with a convex subtree $S$ of the Cayley tree $\mathcal T$ of $\pi_1 R$, with the lift of $p$ at $1$. Starting at $1$, the two words give vertices $X,Y$ of $\mathcal T$.
Let $M$ be the vertex of $[X,Y]$ at distance $\lfloor d(X,Y)/2\rfloor$ from $X$. Let $P$ be the nearest point of $S$ to $M$. Slide along the path from $1$ to $P$ in $S$. This gives the unique normalized pair $(p',a')$ in the sliding orbit. Indeed, sliding changes just the choice of root in the same lifted tree, leaving the two absolute endpoints, the rounded midpoint and its projection unchanged. The path to the prescribed root is unique after reduction, and so is its cochain sum. In a normalized block $P=1$.

The normalization test is regular if $x,y$ are read in parallel, with the shorter word padded to the length of the longer. If they share a first letter, the midpoint lies in that branch, so the test says this letter is unavailable at $p$ in $Y_e$. Otherwise the midpoint is $1$ precisely when
\[
                       |x|=\left\lfloor (|x|+|y|)/2\right\rfloor .
\]
If the equality fails, the first edge towards the midpoint is the first letter of the longer word, and again must be unavailable at $p$. This includes the cases of empty words.

\subsection*{Normal form and uniqueness}

For paths starting at $o$, working from the right, normalize successively just after each marker, passing the carry to the preceding block. Combine adjacent markers of the same type and position if the intervening block is the identity, deleting a zero power. Repeat after combinations if needed. Combinations decrease the number of markers. The result has the form
\[
             a_0\,t_{e_1,p_1}^{r_1}a_1\cdots t_{e_l,p_l}^{r_l}a_l,
             \qquad 0<r_i<q_{e_i},
\]
with each $(p_i,a_i)$ normalized for $e_i$, and no such combination possible. Here $p_i$ denotes a vertex, while $q_{e_i}$ denotes the prime for the type.

For clarity, the algebra proving uniqueness is
\begin{equation}\label{eq:freeprod}
             G(B,H)\cong
             \left(\mathop{*}_{e,\ gH_e\in B/H_e} C_{q_e}\right)
                     \rtimes B ,
\end{equation}
where $B$ translates the cosets on the left. Send $t_e$ to the generator at $H_e$. In reverse send the generator at $gH_e$ to $g t_e g^{-1}$, which is well defined by the relations. For a path from $o$ we may close the final endpoint by a fixed ambient path to $o$ to use \eqref{eq:freeprod}. The ambient part before closing is $a_0\cdots a_l$. The $i$th marker has factor index
\[
              \left(e_i,\ (a_0\cdots a_{i-1})d_{e_i,p_i}^{-1}H_{e_i}\right).
\]
Two successive indices agree precisely when the types agree and the intervening path is the $D_e$-image of a path between the two positions. Such an intervening path, if normalized, is empty with equal positions, by the midpoint rule. Thus the free product word is reduced.

The last factor index $(e,gH_e)$ and the full ambient path $a_0\cdots a_l$ determine the orbit
\[
    H_e g^{-1}(a_0\cdots a_l)=H_e d_{e,p_l}a_l .
\]
This is exactly the sliding orbit of the last pair, since paths between two positions are obtained using the chosen paths to them and arbitrary based loops in $Y_e$. Explicitly, if $H_e d_{e,p}a=H_e d_{e,q}a'$, choose $h\in H_e$ with $d_{e,p}a=h d_{e,q}a'$. Then $d_{e,p}^{-1}h d_{e,q}$ is the image of a path $u:p\to q$ in $Y_e$ and $a'=D_e(u)^{-1}a$. This argument allows distinct positions with identical images in the product. Hence the normalized pair is determined. Remove $a_l$ from the ambient path and continue backwards. This proves uniqueness. In particular multiplying on the right by an ambient arrow leaves the reduced list of factor indices and powers unchanged.

\subsection*{Spelling the blocks}

Use one symbol per nonzero marker power, and allow symbols of value the identity for waiting. In a block after type $e$, read $x,y$ in parallel in their given order, spending one step per letter, alternating while both are present and continuing in the remaining word. This costs $|x|+|y|$ steps and implements the parallel test above by a finite automaton. Then read the remaining coordinate paths serially in a fixed order. With each edge in factor $v$ include its contribution $L_{e,v}$ as part of that same symbol. Finally spell
\[
                   z-L_e(a)
\]
in standard coordinate order in $A$, where $z$ is the actual $A$-coordinate of $a$. Call this vector the residual. It is an unrestricted part of the spelling, so there is no need for a finite automaton to sum a cochain. The head $a_0$ is spelled serially with zero cochains. Use finite labels recording the block roles as needed. We will specify at most two waiting steps per block below.

\subsection*{How a one-edge change propagates}

Append one edge in one ambient graph, or a unit of $A$. A central unit changes only the last residual, or the central coordinate of an unmarked head. Otherwise the following observation applies first to the last block and then inductively when a nontrivial carry reaches the block preceding it.

Each of the two endpoints in $\mathcal T$ moves at most one edge. The rounded midpoint moves at most one edge. With one moving endpoint this follows by adding or removing one edge from the segment. With both moving, the distance changes by $0$ or $\pm2$. A change by two extends or shortens the segment at both ends and leaves the midpoint fixed. At constant positive distance $d$ compare the points at parameter $\lfloor d/2\rfloor/d$ on the two geodesics. Convexity of distance in a tree gives the bound one. At distance zero it is immediate. Projection to the subtree is nonexpanding. Therefore the carry has length at most one in $Y_e$. Moreover, if the projection changes, the two midpoints themselves must be the endpoints of that same edge of $S$. Indeed a single edge projects nontrivially to a subtree only if it belongs to the subtree.

A carry of length one from the next marker of type $j$ appends a path $D_j(u)$ to this block. If $S_e,S_j$ are disjoint, neither supported endpoint moves, so propagation stops. Otherwise \eqref{eq:local} says that the change in the central coordinate is exactly accounted for by $L_e$. Removing a new carry $D_e(u')$ at the left also leaves the residual unchanged, by \eqref{eq:local} with $j=e$. Thus throughout a chain of nonzero carries the residuals of the intermediate blocks agree exactly. The final block and a possible stopping block change the residual by at most a fixed constant.

More explicitly, consider the portion between markers of types $e$ and $j$ in the old and new forms. Write $u$ for the incoming path at $j$ and $v$ for the path passed to the left at $e$. The comparison is the commuting rectangle
\[
\begin{tikzpicture}[baseline=-.45ex,>=stealth]
\node (a) at (0,0) {$p$};
\node (b) at (4.2,0) {$q$};
\node (c) at (0,-1.35) {$p'$};
\node (d) at (4.2,-1.35) {$q'$};
\draw[->] (a) -- node[above] {$a$} (b);
\draw[->] (c) -- node[below] {$a'$} (d);
\draw[->,teal,thick] (a) -- node[left] {$D_e(v)$} (c);
\draw[->,teal,thick] (b) -- node[right] {$D_j(u)$} (d);
\end{tikzpicture}
\qquad
      a'=D_e(v)^{-1}\,a\,D_j(u).
\]
The four corners denote the ambient images of the marker positions. Both vertical paths have at most one edge in each graph coordinate. When both are nontrivial, applying $L_e$ and subtracting from the central component of this equality proves the residual assertion above. The right vertical path of one block becomes the left vertical path of the next across the intervening marker by \eqref{eq:slide}.

\subsection*{Keeping time}\label{sec:clock}

A bounded change in duration at each of arbitrarily many blocks would not suffice for synchronous fellow travelling. We arrange that every intermediate block which passes on a nonzero carry has \emph{exactly the same duration} on both sides of the comparison.

Suppose the current marker has type $e$ and the next marker has type $j$. In a comparison with nonzero carry through the current block, the preceding observation puts both midpoints at the respective roots. In particular $x^{-1}y$ is reduced as written and the two arms have lengths $\lfloor n/2\rfloor,\lceil n/2\rceil$, where $n=|x|+|y|$. If the supports are identical, both endpoints move a step and their distance must stay the same since the midpoint moved. Hence $n$ is unchanged. The other coordinates and the residual are unchanged as well. Use no waiting steps for equal supports, disjoint supports, or a block without a next marker.

It remains to treat supports meeting in one factor. Write $v$ for the word on the shared arm, $u$ for the word on the other arm, and $z_0$ for the word in the outside factor $S_j\setminus S_e$. Write $n=|u|+|v|$. When the midpoint is at the root the length of $u$ is
\[
            h(n)=
            \begin{cases}
            \lfloor n/2\rfloor &\text{if the unshared coordinate is first},\\
            \lceil n/2\rceil &\text{if the unshared coordinate is second} .
            \end{cases}
\]
The incoming edge appends the \emph{same} rose letter $c$ to $v$ and $z_0$. Changing the root left multiplies both arms by the same element, so it has no effect on the group word $u^{-1}v$. In a nonzero transfer the length of that reduced word changes by one, and $h(n)$ changes by one because the endpoint of the unshared arm is fixed and the midpoint moves on its geodesic. Thus the two lengths are $N-1,N$ where $h(N)>h(N-1)$. Call such $N$ upper. Declare $0$ lower. Among positive lengths the upper ones are even for the floor function and odd for the ceiling function. In both cases $N-1$ is lower for every upper $N$.

For every block with this ordered pair of types, prescribe the following duration for the three coordinates together, counting the waiting steps at the end of the block.
\begin{equation}\label{eq:padding}
\begin{cases}
 n+|z_0|+2 & \text{if $n$ is lower},\\
 n-1+|z_0 c^{-1}|+2 & \text{if $n$ is upper},
\end{cases}
\end{equation}
where in the upper case $c$ is the last letter of the \emph{formal concatenation} $u^{-1}v$. The length involving $z_0$ is taken after free reduction of labels. This costs either zero or two extra steps. Indeed the upper case needs zero waits if $z_0$ ends in $c$, and two otherwise. This is a regular prescription, using only parity, emptiness, and first and last letters. It is defined even on blocks where the midpoint is off the root.

To check \eqref{eq:padding}, compare from the shorter state to the longer, reversing the incoming edge if necessary. The reduced word $u^{-1}v$ acquires one final letter $c$, and the outside word changes from $z_0$ to the reduction of $z_0c$. Hence the second line at the longer state equals the first line at the shorter state. All other lengths agree. This proves the asserted exact synchronization through arbitrarily many transfers.

\subsection*{Fellow travelling and effectivity}

The spelling language is regular. Endpoints in the finite graphs, marker positions, reduction of each coordinate word, the test at the midpoint, noncombination of adjacent powers (ignoring waits), and the bounded padding rule are all finite-state conditions. One can anticipate the next marker type and check it on arrival. Use canonical labels for the alternating part of the pair and its possible one-coordinate tail, with the tail beginning as soon as one word is exhausted.

Here are details of the metric comparison. For paths $P,Q$ from $o$ take their distance to be the shortest arrow length of $P^{-1}Q$, allowing both orientations. All single-edge carries have uniformly bounded length in this metric. In corresponding blocks the starting points differ by the outgoing carry on the left and the endpoints by the incoming change on the right. These statements follow by multiplying the sliding equalities \eqref{eq:slide}, and hold on either side of a marker. In each graph coordinate the two reduced paths therefore lift to tree geodesics whose starting points and ending points are at distance at most one, after using the initial connector to choose lifts. Explicitly, one path is the reduction of the other with at most one edge prefixed and one suffixed. Their lengths differ by at most two. For precision, the $k$th letters in $x$ and $y$ occur respectively at block times
\[
      k+\min(k-1,|y|),\qquad k+\min(k,|x|).
\]
A common middle edge has ordinal numbers differing by at most one. Hence its two times differ by at most three within the interleaving. In each later coordinate the initial offset is bounded by twice the number of preceding coordinates. These are the same oriented edges in $X_v$, since the comparison reduces a path after adjoining the two connectors. The unmatched ends have bounded lengths. This argument also bounds partial cochain differences, since the matched edges have identical contributions and all edge weights lie in a finite set. Spelling the residual vectors in coordinate order preserves a uniform bound since the two vectors differ by a bounded amount. These estimates include the unrestricted head, with zero weights. They give a uniform fellow-traveller bound within corresponding blocks starting at the same time, allowing waiting at the shorter endpoint.

After one ambient change only a terminal string of blocks is affected. By \eqref{eq:padding} and the equal-support case, all blocks strictly between the final and stopping blocks keep their durations, and each marker takes one step. For an explicit estimate, let $d$ be the number of graph factors, $W$ the largest $\ell^1$-norm of any $L_{e,v}$ on an edge, and $C$ the analogous bound for $\lambda_e$ (taking zero for an empty family). Put $D=\max\{1,C+2W\}$. In the stopping block a single incoming carry changes the residual by at most $C+2W$, and removing any left carry contributes zero to the residual change. In the final block a single graph edge contributes at most $W$, or a central unit at most one. The head uses zero cochains. Thus the duration changes by at most $2d+D+2$ at each of these at most two exceptional blocks, including the waits. The total time offset at every block boundary is therefore uniformly bounded. This proves synchronous fellow travelling for an ambient edge or central unit. Appending a marker simply appends a power or combines with the last power if the tail is empty and both type and position agree. A cancellation removes that last power. Only bounded terminal padding can change, since the rule for the preceding block looks ahead only to the type of the next marker.

Finally, choose fixed ambient paths $T_q:o\to q$ to all product vertices, with $T_o$ empty. Code each spelling arrow $b:q\to q'$ by a letter of value $T_q b T_{q'}^{-1}$ in the group, including inverses and identity letters as needed. Include also elementary arrows with zero cochain. Restrict the normal forms to loops at $o$. A prefix $P$ ending at $q$ now evaluates to $P T_q^{-1}$, so bounded connectors still give bounded group distances. Multiplication by a generator amounts to appending a path of uniformly bounded length in elementary arrows, since the finite cochain values can be spelled by central units. Apply the groupoid comparison at each step, allowing intermediate endpoints different from $o$, and add the bounds. This proves the right synchronous fellow-traveller property.

This is the finite-alphabet convention in which a generator can name the identity and several letters can name the same element. If desired, letters with equal values may be identified by a length-preserving relabeling. Two different elements cannot acquire the same word, since its evaluation has not changed.

For the infinite groups in our reduction one can also exclude identity generators. Choose a group element $h$ distinct from $1$ and every old letter value. Replace every letter of value $s$ by the two letters of values $h,h^{-1}s$, enlarging and symmetrizing the alphabet. This uniform substitution preserves regularity. At even times use the old bound, converted between the two finite word metrics, and at odd times add two steps. Each new multiplier is a bounded old word, so the triangle inequality supplies the comparison for it.

The construction uses finite graphs and integer cochains. If the $L_{e,v}$ are only assumed to exist, solve the finite system of integral linear equations \eqref{eq:local}. For completeness, even an unspecified fellow-traveller constant causes no effectivity issue. The word problem here is uniform by \eqref{eq:freeprod}. One tests membership in $H_e$ by lifting a reduced word in one supported coordinate to $Y_e$, checking it is a based loop and comparing all other coordinates including the cochain sum. This tests equality of cosets and hence allows free product reduction in \eqref{eq:freeprod}. If the automatic generators are to appear in the input presentation, add their names and defining words by Tietze transformations. For successive radii build the finite word-difference automata on the corresponding group balls, intersected with pairs of normal forms using end padding. For each generator require the final difference to equal it, and test by regular language inclusion whether the first projection contains every normal form. Include the identity multiplier as well. These tests eventually succeed by fellow travelling. All accepted pairs are correct by the difference update $(d,s,t)\mapsto s^{-1}dt$ for paired letters $s,t$ (padding interpreted as the identity), and uniqueness of normal forms gives completeness as soon as the tests succeed. This proves Proposition~\ref{prop:auto}.\hfill$\square$

\medskip
\noindent\emph{Proof of Theorem~\ref{thm:main}.}
Given a machine and input, construct the two presentations of Section~\ref{sec:groups}. By Proposition~\ref{prop:auto} they are automatic in all cases, with computable automatic structures. They are isomorphic exactly when the machine halts, by Lemmas~\ref{lem:permutation}--\ref{lem:cover} and Proposition~\ref{prop:iso}. Running a recognizer for nonisomorphism alongside the machine would decide halting.\nobreak\hfill$\square$

\clearpage
\section*{Lean formalization}

The ancillary files contain a proof of Theorem~\ref{thm:main} in Lean~4.19.0 relative to the external results described below. The main statements are in \texttt{anc/lean/Main.lean}, in the namespace \texttt{AutomaticIsomorphism}.

\subsection*{The reduction}
Let $x$ consist of a two-counter machine and an initial configuration. Write $P_x,Q_x$ for the finite presentations produced by \texttt{Iso.Compute.make} and $G_x,H_x$ for the groups they present. The theorem \texttt{pair} proves that both groups are synchronously automatic and that
\[
   G_x\cong H_x \quad\Longleftrightarrow\quad
   \text{the computation from }x\text{ halts}.
\]
This statement assumes neither automaticity nor undecidability.

The formalization uses a variant of the encoding in Section~\ref{sec:flow}. In place of the branched-cover argument of Lemma~\ref{lem:cover}, it uses explicit Nielsen automorphisms and point inversions of $\Z^2$. It proves the stabilizer and sign assertions algebraically. For Proposition~\ref{prop:auto} it treats the entire family used in the reduction, including the regular language of normal forms, the timing of successive carries and the synchronous multiplier automata. The general statement for arbitrary systems of immersed graphs and the algorithm in Section~\ref{sec:auto} for producing automata from such data are outside the formalization.

\subsection*{External inputs}
The formalization assumes the standard facts that a free group of rank three is torsion-free, has malnormal maximal cyclic subgroups and acts freely and transitively on the vertices of its locally finite Cayley tree. It uses the fact that, modulo inner automorphisms, two full twists generate the automorphisms preserving each of the four oriented peripheral conjugacy classes (Section~\ref{sec:surface}). It also uses Bass--Serre theory for the star of groups in Lemma~\ref{lem:mark}.

The external input for \texttt{nonrecognition} is the undecidability of two-counter halting \cite[Theorem~6]{Du}, specialized to the programs in the formalization. This specialization uses the fact, justified outside Lean, that the operations of these programs and the search for the first answer are Turing-computable. The theorem \texttt{supplied} also uses the uniform partial algorithm for finding an automatic structure from a presentation of an automatic group \cite[Theorem~5.2.4]{ECH}.

The file \texttt{anc/lean/README.md} lists the precise hypotheses. To reproduce the verification, run \texttt{python3 check.py} in \texttt{anc/lean/} with Lean~4.19.0.

\section*{AI assistance}
The author asked whether nonisomorphism of automatic groups is recognizable and directed the investigation. OpenAI's ChatGPT and Codex contributed substantially to finding the construction and the proofs. They also searched the literature, checked the arguments, drafted and revised the manuscript, and wrote and tested the Lean code.

\bigskip
\noindent
{\small\textsc{Daniel T. Wise}\\
Department of Mathematics, Weizmann Institute of Science, Rehovot, Israel\\
\href{mailto:daniel.wise@weizmann.ac.il}{\texttt{daniel.wise@weizmann.ac.il}}\par}
\end{document}